\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[unicode,colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Exact overlaps and full slices for self-similar sets and measures in Euclidean space},pdfauthor={Axel Hu},pdfkeywords={self-similar sets, exact overlaps, dimension, entropy, invariant slices, Lean}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\cO}{\mathcal O}

\newcommand{\ad}{\operatorname{Ad}}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dd}{\dim_{\mathrm H}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\snap}{fcb33c468b02eb811d8cf48b82afc69eaae91d5f}
\newcommand{\base}{https://github.com/AxelHu/entropy-and-tensors}
\newcommand{\entry}[2]{\href{\base/blob/\snap/papers/#1/Statement.lean}{#2}}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Exact overlaps and full slices for self-similar sets\\and measures in Euclidean space}
\author{Axel Hu\thanks{AI disclosure: Dot, an AI assistant, was used extensively to
develop and check the mathematical arguments, write the Lean proofs
and prepare the manuscript. See Section~\ref{audit} for the source,
scope and independent statement files.}}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove Hochman's Conjecture 1.3 on self-similar sets in arbitrary
Euclidean dimension, including the strengthening suggested after it.
Suppose a finite affinely irreducible system of contracting similarities
has no exact overlaps and its attractor has Hausdorff dimension below
both the similarity dimension and the ambient dimension. We find a
nonzero proper invariant subspace and a compact subset of the attractor
of the same Hausdorff dimension as the attractor such that every
nonempty slice of this subset parallel to the subspace has the
dimension of the subspace. We also determine the Hausdorff dimension
of the parameter set of all full slices in that direction. For
self-similar measures we prove a dimension formula minimizing, over
invariant subspaces, the dimension of the subspace plus the entropy
rate of exact quotient maps divided by the Lyapunov exponent.
There is no separation condition or restriction on the rotation group.
The measure formula and the slicing theorems have end-to-end Lean 4 proofs.
\end{abstract}

\begingroup
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2.3em}}
\makeatother
\small
\tableofcontents
\endgroup
\newpage

\section{Introduction}\label{intro}

A finite family of contracting similarities may have far fewer
distinguishable compositions at its natural scale than it has words.
On the line, a dimension drop forces an exact equality between two
compositions. In higher dimensions there is another possibility:
some directions can already be full while there is room for more
dimension in the other directions. We identify the dimension in
terms of exact coincidences on quotients and show that a drop without
an exact overlap forces a set of points of full Hausdorff dimension
lying on full slices in one common direction.

\subsection{Main results}
Let $E$ be a finite-dimensional real Euclidean space, $d=\dim E$, and
$\A$ a nonempty finite alphabet. Write
\[
  f_a(x)=b_a+r_a U_a x,\qquad 0<r_a<1,\qquad U_a\in O(E)
       \quad (a\in\A).
\]
Assume \emph{affine irreducibility}: there is no nonempty proper affine
subspace mapped into itself by every $f_a$. Equivalently the nonempty
compact attractor $X=\bigcup_a f_a X$ affinely spans $E$. Indeed its
affine span is preserved, and every nonempty closed invariant affine
subspace contains all infinite coding limits. For words we use
$f_{uv}=f_u\circ f_v$ and $f_w=B_w+r_w U_w(\cdot)$, with $r_w$ and
$U_w$ the corresponding products. A subspace $V$ is \emph{invariant}
if $U_a V=V$ for every $a$. Write $\pi_V$ for the orthogonal projection
onto $V^\perp$, so the subscript denotes the kernel. Put
\[
 D=\dd X,\qquad \sum_a r_a^\sigma=1,\quad \sigma\ge0,\qquad
 G_V=\{x\in X:\dd(X\cap(x+V))=\dim V\}.
\]
Here and below $\dd$ denotes Hausdorff dimension. We say there is an
\emph{exact overlap} if two distinct words of the same positive length
give the same similarity. When $d>0$ allowing unequal lengths gives
the same condition: from $f_u=f_v$ one gets $f_{uv}=f_{vu}$. If the
two concatenations coincided as strings, the shorter of $u,v$ would
be a prefix of the longer, and cancelling it would make a nonempty
contracting word the identity.

\begin{thm}[Full slices]\label{setthm}
At least one of the following holds:
\begin{enumerate}
\item $D=\min(d,\sigma)$.
\item There is an exact overlap.
\item There exist an invariant subspace $V$ of dimension $0<k<d$
and a compact set $F\subseteq G_V$ such that
\begin{align}
 \dd F=\dd G_V &=D,\label{full}\\
 \dd\pi_V F=\dd\pi_V G_V &=D-k,\label{par}\\
 \dd(F\cap(x+V)) &=k \qquad\text{for every }x\in F.\label{all}
\end{align}
\end{enumerate}
\end{thm}

This proves Hochman's Conjecture~1.3 \cite[p.~6]{H}, which asks for
$G_V\ne\varnothing$ in the third alternative, as well as the stronger
possibility $\dd G_V=D$ suggested just after it. The quantifiers in
\eqref{all} are important: one compact set and one direction work
for all its points, and the slices can be taken inside that set.
In \eqref{par} it is the good points that are projected, not necessarily
all of $X$. Full dimension does not imply positive volume.

Now choose $p_a>0$ with $\sum_a p_a=1$ and let $\mu$ be the
self-similar probability, so $\mu=\sum_a p_a(f_a)_*\mu$.
Write $W_n$ for an independent $n$-letter word of law
$p_w=\prod_i p_{w_i}$. Use natural logarithms and set
\[
 \ell_w=-\log r_w,\quad\chi=\sum_a p_a\ell_a,\quad
 l_-=\min_a\ell_a>0,\quad l_+=\max_a\ell_a .
\]
For invariant $V$ let $f_w^V$ be the induced affine map on
$E/V=V^\perp$, so $\pi_V f_w=f_w^V\pi_V$. Its discrete Shannon entropy
and entropy rate are
\begin{align}
 H_V(n)&=H(f_{W_n}^V)=-\sum_{w\in\A^n}p_w
          \log\sum_{\substack{v\in\A^n\\
             f_v(x)-f_w(x)\in V\ \forall x\in E}}p_v,
    &h_V&=\lim_{n\to\infty}H_V(n)/n .
 \label{eq:rate}
\end{align}
The limit exists by subadditivity. The label is the \emph{whole map},
not just a position. In particular rotations are not supplied for free.

\begin{thm}[Exact quotient entropy]\label{main}
The minimum
\begin{equation}\label{eq:formula}
 D_p=\min_{V\ \mathrm{invariant}}\left(\dim V+\frac{h_V}{\chi}\right)
\end{equation}
is attained. For $\mu$-almost every $x$,
\[
       \lim_{r\downarrow0}\frac{\log\mu(B(x,r))}{\log r}=D_p .
\]
Here $B(x,r)$ is an open ball. Every set of positive outer
$\mu$-measure has Hausdorff dimension at least $D_p$, and some
Borel set of full measure has Hausdorff dimension $D_p$.
\end{thm}

For example, if there is no nonzero proper invariant subspace, the
answer is $\min(d,h_0/\chi)$. For a general system the minimizing
subspaces have a geometric meaning.

\begin{thm}[Almost sure slices]\label{slices}
For each fixed invariant $V$, at $\mu$-almost every $x$,
\begin{equation}\label{sl}
  D_p-\frac{h_V}{\chi}\le \dd(X\cap(x+V))\le\dim V .
\end{equation}
In particular $\mu$-almost every point belongs to a full slice
parallel to $V$ if $V$ attains \eqref{eq:formula}.
\end{thm}

Here is the short deduction of the original trichotomy. The number
$\sigma$ exists and is unique by strict monotonicity. The cylinders
$f_w X$, $|w|=n$, cover $X$ with diameters tending uniformly to zero
and total $\sigma$-cost at most $(\diam X)^\sigma$ (count sets if
$\sigma=0$). Thus $D\le\min(d,\sigma)$. If the first two alternatives
fail, take $p_a=r_a^\sigma$. Since $\mu$ is supported on $X$,
\[
    D_p\le D<\min(d,\sigma).
\]
At $V=E$ the value in \eqref{eq:formula} is $d$. At $V=0$ all
equal-length words give distinct maps, so $h_0=H(p)=\sigma\chi$.
Consequently an attaining $V$ has $0<\dim V<d$.
Theorem~\ref{slices} gives $G_V\ne\varnothing$.

\paragraph{Why this does not yet prove Theorem~\ref{setthm}.}
The dimension of the above probability can be strictly smaller than
$D$. For instance consider the seven planar maps
\[
 (x,y)\longmapsto ((x+i)/3,(y+j)/3),\qquad
 \begin{cases}
 j=0,\ i\in\{0,1,2,\sqrt2\},\\
 j=2,\ i\in\{0,1,2\}.
 \end{cases}
\]
There are no exact overlaps: the coefficient of $\sqrt2$ determines
its positions by uniqueness of finite ternary strings, and then both
remaining digit strings are determined. Both rows cover the unit
interval horizontally, so $X$ is the product of that interval and
the middle-thirds Cantor set. Hence
$D=1+\log 2/\log 3<\sigma=\log 7/\log 3$.
For the uniform law the horizontal kernel gives
$D_p\le1+H(4/7,3/7)/\log 3<D$.
Even using a sequence of nearly maximizing laws would leave an
obstruction: varying directions can give exact coincidences at
growing word lengths without giving any useful coincidence in the
limiting direction.

\subsection{Background and strategy}
Exact dimensionality without separation follows already from
Feng and Hu \cite[Theorem~2.11]{FH}. Our concern is to compute
the numerical dimension from \emph{finite exact equalities}.
Hochman's inverse results on the line \cite{H1} and in higher
dimension \cite[Theorem~1.4]{H} explain the role of
super-exponentially close cylinders. The issue here is to pass
all the way to equality. The entropy-rate formula on the line
was obtained in \cite{O,KK}. Kittle and Kogler discuss a
higher-dimensional extension for virtually solvable rotation groups
\cite[pp.~3, 7]{KK}; see also Rapaport \cite{R} for diagonal
self-affine systems. We use the idea of exchanging old blocks
and the many-copy and scalar threshold arguments of the line
proofs. The rotations in our problem need not have sublinear
entropy, and revealing their products can cost a positive rate.

The main estimates concern finite probability spaces.
At the natural resolution $r_w$ the translation $B_w$ costs
about $ns$ nats to record, where $s$ is the grid rate in
Section~\ref{rates}, distinct from the similarity exponent $\sigma$.
A projection that loses a full unit of dimension per deleted coordinate
is called saturated. Passing to the quotient by the largest saturated
subspace reduces the problem to showing $s=h_0$ when none but the
zero subspace is saturated. We call this last case \emph{strict}.
The proof has three steps.
\begin{enumerate}
\item In a strict system, exchanges that can be distinguished at a
given scale are rare when summed over \emph{all} fine scales
(Proposition~\ref{prop:disp}). We use a single coarse-to-fine
information increment to test many much older blocks.
\item The sum of the probabilities of making an atypical choice can
be small even if the choices carry positive entropy per letter.
Section~\ref{tree} handles this distinction. On one summand a sum of
several independent replicas controls rare choices. On the other we
need a single observation capable of distinguishing nearby parameters.
\item Sections~\ref{rot} and \ref{det} construct this observation.
Short words supply sufficiently many small rotations without hiding
the actual contraction ratio. A short arc of rotated displacements
is tested against projected small-ball bounds. It is essential that
a deletion used in those bounds work for a whole list of centers.
\end{enumerate}
Section~\ref{measure} passes to the probability measure. A direct
comparison of masses on projected events then proves
Theorem~\ref{slices}, without a dimension-conservation assumption.
For Theorem~\ref{setthm} we use grid entropy, not exact coincidence,
to mix nearly optimal laws and select a common invariant space.
Only then do we count exact quotient maps. One family of separated
words supplies both the ambient dimension and all the slices.

Sections~\ref{rates}--\ref{measure} prove Theorem~\ref{main};
Sections~\ref{tool}--\ref{heavy} prove Theorem~\ref{slices};
Sections~\ref{tworates}--\ref{compact} prove the strengthened
Theorem~\ref{setthm}. See Section~\ref{audit} for the independently
checkable formal statements. All constants in the estimates may
depend on the fixed system and, when relevant, its letter law.

\section{Natural readings and transverse estimates}\label{rates}

If $d=0$ all labels are constant and the conclusions are immediate;
we may take $d>0$. A zero-dimensional quotient in the reduction
below requires no further argument. We use the grid $[x]_t=\floor{e^t x}$ in fixed orthonormal
coordinates, with $[x]=[x]_0$. Let $R\ge1$ be a radius such that
every map carries the closed $R$-ball at zero into itself. Write
$P_w=B_w/r_w$ and $\pi_V$ for orthogonal projection to $V^\perp$.
Even when $V$ is not invariant, define
\[
 L_V(n)=H([\pi_V P_{W_n}]\mid r_{W_n}),\qquad L(n)=L_0(n).
\]
The scalar itself costs at most $|\A|\log(n+1)$ by counting
multiplicities. In entropy comparisons we repeatedly use that
a ball of fixed radius meets only boundedly many unit boxes,
also after a rotation or translation.

\subsection{The maximal saturated kernel}
For independent words $x,y$,
\[
 \pi_V P_{xy}=r_y^{-1}\big(\pi_V P_x+
          U_x\pi_{U_x^{-1}V}B_y\big).
\]
On conditioning on both scalars the left hand grid determines
$[\pi_V P_x]$ up to bounded ambiguity. Given $x$ as well, it
determines $[\pi_{U_x^{-1}V}P_y]$ up to bounded ambiguity. Hence
\begin{equation}\label{eq:super}
 L_V(m+n)\ \ge\ L_V(m)+\E_{x=W_m}L_{U_x^{-1}V}(n)-C .
\end{equation}
At $V=0$ this gives the limit $s=\lim L(n)/n$ and
$L(n)\le ns+C$. Put $D_*=s/\chi$.
Throughout this proof $C$ denotes a finite constant allowed to
change between estimates. For any $V$,
\begin{equation}\label{eq:delete}
 0\le L_V(n)+n\chi\dim V+C-L(n)=:\Delta_V(n).
\end{equation}
Indeed conditional on $r_w$ the deleted component has diameter
at most $2R/r_w$ in a space of dimension $\dim V$.

Call $V$ saturated if $\Delta_V(n)=o(n)$. For any fixed pair
$V,W$, submodularity gives
\[
 L_{V+W}(n)+L_{V\cap W}(n)
          \le L_V(n)+L_W(n)+O_{V,W}(1).
\]
The coarser projection onto $(V+W)^\perp$ is recoverable
separately from each label with bounded ambiguity. The two
labels together recover the projection onto $(V\cap W)^\perp$
with an error depending on the angle, which is fixed here.
Since dimensions obey the modular identity, saturated
subspaces are closed under sum. Also \eqref{eq:super} and
\eqref{eq:delete}, with $m$ fixed and $n$ growing, imply
saturation of $U_x^{-1}V$ for each $m$-word $x$ if $V$ is
saturated: all slacks are nonnegative and all words have positive
probability. A saturated subspace of maximal dimension therefore
contains all the others and is invariant. 

For invariant $V$, $L_V(n)$ agrees up to a bounded error with
the natural reading in $E/V$. Changing the ambient grid to one
in the subspace costs only a bounded amount. It follows from
\eqref{eq:delete} and $L_V(n)\le H_V(n)$ that
$D_*\le\dim V+h_V/\chi$. For the largest saturated $V$, the
first inequality, comparing $D_*$ to $\dim V$ plus the natural
dimension downstairs, is an equality. Any saturated invariant
kernel downstairs would lift to a saturated invariant kernel
upstairs containing $V$. The quotient therefore is strict, and
it still has full affine span by taking preimages. It remains to
prove
\begin{equation}\label{eq:strict}
                 s=h_0\quad\text{for a strict system}.
\end{equation}

\subsection{Projected words of small mass}
Under strictness no line is saturated, even a noninvariant one.
There are $\rho>0$ and $C$ such that for every line $V$,
\begin{equation}\label{eq:uniform}
          L_V(n)\ge n\chi(D_*-1+\rho)-C .
\end{equation}
To see this, at each direction choose a block length $m$ with
$L_V(m)-m\chi(D_*-1)$ larger than the cost in \eqref{eq:super}
plus the grid comparison constant and a positive margin.
Such excess is unbounded, since otherwise $V$ would be
saturated. For this finite block, on a neighborhood of the
direction, the projected positions move by at most one, so
the entropy drops by at most the grid constant. Use a finite
cover of the sphere, take the smallest surplus per letter
and iterate \eqref{eq:super}, choosing a block anew at the
current direction. The leftover length is bounded.

We record a consequence used at three points. For $V=0$ take
$k<D_*$; for lines take $k<D_*-1+\rho$. For each fixed $C_0>0$
there exists $c>0$ such that for large $t$, $t\le n l_-$,
one can delete words of probability at most $e^{-ct}$, leaving
\begin{equation}\label{eq:light}
 \sup_z\pr\big\{W_n\text{ retained},
       \ |\pi_V B_{W_n}-z|\le C_0e^{-t}\big\}
                     \le e^{-kt}.
\end{equation}
Constants are uniform over the indicated kernels; the deletion
may depend on $V$ but not on the center $z$.
The assertion for $V=0$ does not require strictness; only the
existence of the natural grid rate is used then.

Here is the finite-block argument for $C_0=1$, $k>0$.
Choose $\gamma>k$ still below the relevant bound. Use a common
large block length $m$. Given the previous blocks, let $J$ be
the surprise of the new projected label conditional on its
scalar at the current direction, that is, minus the logarithm
of its conditional probability. If the remaining depth is
at least $m l_+$, fixing the target and the scalar restricts
this label to a list of size $\le e^C$ independent of $m$.
There is a positive $\theta$ such that
\[
          \E\exp\{-\theta(J-\gamma\ell_{W_m}-C)\}\le1.
\]
Indeed the mean of the parenthesized variable is at least
one by increasing $m$, and the variable is bounded uniformly
over the directions for this fixed finite alphabet of blocks.
Apply the estimate recursively while the remaining depth is
at least $m l_+$, subtracting the actual block duration each
time and pulling back the kernel and center. Weighting by
$\exp(J-C)$ cancels the label probability and pays for the
bounded list, conditional on the scalar. Thus the weighted
mass reaching any target is bounded, while an exponential
moment bounds the probability of total surprise minus list
costs below $kt$. The unused depth is bounded by $m l_+$.
Slightly reducing the exponent accommodates $C_0$; for $k\le0$
the inequality is trivial.

\subsection{Uniform increments in absolute coordinates}
Set $A_t(n)=H([B_{W_n}]_t)$. A useful bound, valid even without
strictness, is
\begin{equation}\label{eq:survey}
             I(x;[B_{xy}]_t)\le ms+C,\qquad t\le n l_-,
\end{equation}
for $x=W_m$ and $y$ an independent $n$-word.
For clarity, let $J(k)=H(r_{W_k},[P_{W_k}])$. Append another
independent $k$-word to $xy$. Its full natural report predicts
$[B_{xy}]_t$ up to a bounded list. Together with $x$ it also
recovers the natural report of the $n+k$ suffix up to bounded
ambiguity. The chain rule gives
\[
         I(x;[B_{xy}]_t)+J(n+k)\le J(m+n+k)+C.
\]
Iterate with $k=0,m,2m,\ldots$ and use $J(k)/k\to s$.
This proves \eqref{eq:survey} uniformly at all admissible depths.

For every $\eps>0$,
\begin{equation}\label{eq:increment}
 A_{t+b}(n)-A_t(n)\le (D_*+\eps)b+C_\eps,
             \qquad b\ge0,\quad t+b\le n l_- .
\end{equation}
Prepend $m$ letters with $|m\chi-b|\le\chi$.
At depth $t+b$ this extension changes the unconditional
entropy by $O(1)$: couple two initial segments of the same
sequence. Conditioning on the prepended letters costs at
most $ms+C$ by \eqref{eq:survey}. At fixed prefix the
conditional entropy differs from $A_t(n)$ by at most
$C+d|\ell_{W_m}-b|$ by grid comparison. The mean absolute
deviation is $O(1+\sqrt m)$ by independence. 

Finally \eqref{eq:light} gives a projected entropy lower
bound $kt-O(1)$ for all admissible $t\ge0$ and any translated
or rotated grid. To obtain the same bound for an increment of
length $b$, condition on successive letters until the remaining
depth first falls to $b$ or below. The loss by overshoot is
bounded by $l_+$, and at that point the coarse grid costs only
$O(1)$. Applying this to lines and subtracting from
\eqref{eq:increment} gives, after shrinking $\rho$,
\begin{equation}\label{eq:vertical}
 H([Y]_t\mid [Y]_{t-b},[\pi_V Y]_t)
      \le(1-\rho)b+C,\quad
       Y=B_{W_n},\quad l_+\le b\le t\le n l_- .
\end{equation}
Both conditioning labels can be inferred from the fine label
with bounded ambiguity.

\section{A finite exchange argument}\label{disp}
Assume strictness. Write $F_w=(P_w,U_w)$, viewed as the affine
map $z\mapsto P_w+U_w z$. Give pairs $(v,T)$ the norm
$\max(|v|,\|T\|_{\mathrm{op}})$. The following estimate controls
choices over arbitrarily long ranges of scales.

\begin{prop}\label{prop:disp}
For integer $j\ge0$ join two $n$-words of the same probability
and scalar if
\[
          c e^{-j}\le \|F_x-F_y\|\le C e^{-j}
\]
for fixed $0<c<C$. There are vertex covers $B_j$ of these
graphs such that, for each $\eps>0$,
\[
              \sum_{j\in S}\pr(W_n\in B_j)\le C_\eps+\eps n
\]
for every finite $S$ and all $n\ge1$.
\end{prop}

\subsection{A detectable displacement}
Put $Z=e^t B_{W_N}$ with $t\le Nl_-$. For any fixed
$0<c_1<C_1$, there is a
$\delta>0$ such that for all sufficiently large admissible $t$
and each $c_1\le|z|\le C_1$,
the following transfer inequality \emph{fails}:
\begin{equation}\label{eq:offer}
 \E u(Y)\le\E v(X)+\delta
 \quad\text{for all }0\le u,v\le1\text{ with }
 u(y)\le v(x)\ \text{if }|Z(y)-Z(x)-z|\le\delta.
\end{equation}
Here $X,Y$ each have the law of $W_N$ and $Z(x)=e^t B_x$.
For example, a coupling with the indicated displacement except
on mass $\delta$ would give \eqref{eq:offer}. The proof does
not require a coupling theorem.

To see this take a large fixed $M$, $\delta=M^{-2}$, and
let $k$ record $[Z/M]$ and $[\pi_{\R z}Z]$, and $f=[Z]$.
For $i=0$ let $R_i(x,y)$ mean equality of $k,f$; for
$1\le i<M$ allow $Z(y)$ to be within a fixed box error
plus $i\delta$ of $Z(x)+iz$. Take the error large enough
to include the diameter of a unit box. Set
\[
 u_i(x)=\min\left(1,\sum_{y:R_i(x,y)}
             \frac{p_y}{\pr\{k(Y)=k(y)\}}\right).
\]
The transfer inequality implies $\E u_i\le\E u_{i+1}+\delta$.
For fixed $x$ only boundedly many $k(y)$ occur throughout
this list, and for fixed $x,y$ only boundedly many $i$
occur. Thus $\sum_i u_i(x)\le C$, whence
$\E u_0\le (C+1)/M$. This is the mean conditional
probability of one's own fine label. By Jensen,
$H(f\mid k)\ge\log M-O(1)$, contradicting
\eqref{eq:vertical} with $b=\log M$.

Consider now a finite random prefix $w$ with
$a_0\le e^K r_w\le1$ for a fixed $a_0>0$, and an independent
fresh suffix $W_N$. Observe $e^K f_w(B_{W_N})$ at depth $t$
using a grid shifted in scaled coordinates by the same
$i/q$ in each coordinate. Average the information about $w$
over $0\le i<q$ and denote it by $I_t$. Put $b=\log(q^2+1)$.
At $t-b,t,t+b$ the grids with the same shift are nested.

Call a pair a jump at $t$ if it has equal scalar,
\[
 c_1\le e^t |P_w-P_{w'}|\le C_1,\qquad
 e^t\sup_{|y|\le R}|U_w y-U_{w'}y|\le\delta/2 .
\]
For a sufficiently large fixed $q$, every coupling of two
copies of the prefix satisfies
\begin{equation}\label{eq:jump}
        c_2\pr(\text{jump})\le I_{t+b}-I_{t-b}
\end{equation}
for a constant $c_2>0$ and all sufficiently large admissible $t$.
In fact reveal the pair to the experimenter and choose one
endpoint by a fair bit. The fine observation on a jump carries
a fixed positive information about this bit. Equality of
fine cells forces the two suffixes to satisfy the displacement
condition in \eqref{eq:offer}, after rotating $e^t(P_w-P_{w'})$
and allowing the angular error and the fine box error. If the
output laws were within $\delta$ in total variation, the
transfer inequality would follow, by comparing extrema on
common cells. A binary entropy inequality gives the positive
information bound. At coarse resolution, taking the same
suffix at both ends makes the readings agree except for at
most $d$ of the $q$ shifts: in each coordinate the difference
is below $1/q$. Coarse information averaged over shifts is
therefore at most $d/q$. Outside the jump event the
information increment is nonnegative by nesting. The chain
rule bounds the average bit increment by the prefix increment,
since the observation depends only on the chosen endpoint.

\subsection{An undisturbed block at a random stop}
Fix a length $M_0$ of interest and take $K\ge M_0l_+$.
For a sequence of independent letters stop with the increments
of the function
\[
          u\longmapsto \min(1,\max(0,(u-K)/(2l_+)))
\]
along prefix durations. These weights sum to one. The stopped
duration lies between $K$ and $K+3l_+$. Appending fresh
letters, then truncating to any sufficiently long deterministic
length, gives the original product law by telescoping.

One can display the stopped prefix as $xwu$, where $w$ has
length $M_0$ and $u$ is the final letter. Before weighting, sum
over all possible lengths of $x$ with product weights.
The extra stop weight depends only on $\ell_x+\ell_w$ and
$\ell_u$. For each fixed $w,u$ the total weight integrated
over $x$ is at least $l_-/(2l_+)$: along every realization
of the earlier letters there is a first crossing of $K$
by $\ell_x+\ell_w$, with overshoot at most $l_+$.
Consequently a scalar-preserving exchange of two copies of $w$
preserves the stopping weights and suffers only a constant
loss of mass. Adding a common past $x$ just rotates the
parameter differences; adding the terminal $u$ changes the
jump bounds by fixed factors, provided the angular tolerance
was chosen sufficiently small.

For this stopped experiment
\[
              I_t=A_{K+t}(N)-A_t(N)+O(1)
\]
when $N$ is sufficiently large. Indeed, after appending a fresh
$N$-word, truncate back to length $N$ for the total entropy;
the tail error is bounded in grid units if $K+t\le Nl_-$.
For conditional entropy use the bounded normalized scalar.
By \eqref{eq:increment} and the ambient entropy lower bound,
$I_t-I_T\le\eps t+C_\eps$ for $T\le t\le3T$, uniformly in
$K,M_0$. Disjoint windows of radius $b$ in this range give
some $t$ with arbitrarily small right hand side in
\eqref{eq:jump}, by choosing $\eps$ small and then $T$ large.

In particular, for any fixed jump bounds and $\eta>0$, choose
the angular tolerance and $T$ independently of $M_0$.
For every $M_0$ there exists $t\in[T,3T]$ at which the
equal-probability jump graph on $M_0$-words has a vertex
cover of mass at most $\eta$. Indeed exchange the endpoints
of a maximal matching, fixing the unmatched vertices.
The moved vertices meet every edge.

\subsection{Many scales, one cover}
Full affine span gives an integer $b_0\ge0$ and a constant $c_0>0$ with the following property: for each affine
map $P$ there is a $b_0$-word $u$ such that
\[
            |P(f_u(y))|\ge c_0\|P\|\quad (|y|\le R).
\]
Indeed the forward orbit of a fixed point of one letter
affinely spans $E$. Use compactness on the unit sphere of
affine parameters and append repetitions of that letter to
make all probes equally long and sufficiently small.

Take maximal matchings at the scales of Proposition~\ref{prop:disp},
and let $v_j$ be the total mass of the matched vertices at scale $j$.
These vertices form a cover. In a very long $M_0$-word read from the
right until the suffix $w$ first crosses duration $j-t$.
Before $w$ take the next $b_0$ letters $u$, then the next
$n$ letters $v$. Try exchanging $v$ with its matched partner
$v'$. For every fixed $w$, with conditional probability at least
$c_3 v_j$, the pair is matched and
\[
       c_4 e^{-j}\le |(F_v-F_{v'})(f_u(B_w))|\le C_4 e^{-j}
\]
by the probe property. This success is symmetric in the
endpoints. The normalized translation difference after
appending $uw$ is the displayed difference divided by $r_{uw}$,
hence comparable to $e^{-t}$. The rotation difference is
still $O(e^{-j})$. Thus for $j$ sufficiently large compared
with $3T$, success makes a jump in the long-word graph.

Separate the requested $j$'s by residue classes modulo
$\lceil(n+b_0+1)l_+\rceil$. Within a class, inspect them in
increasing order. At each trial all earlier tests have been
decided by the suffix just read. Exchange only on the first
success. This preserves probability and the first-success
event, so the probability of any success is at most $2\eta$
by the common vertex cover. On the other hand each trial
contributes at least $(1-2\eta)c_3 v_j$ to this probability.
Summing over the $O(n)$ classes gives the required estimate
by making $\eta$ arbitrarily small. Any finite set of requested
scales fits, since $M_0$ is chosen before $t$ but the range
$[T,3T]$ is fixed independently of $M_0$.

\section{The cost of rare answers}\label{tree}

We describe how to turn a detection statement into
\eqref{eq:strict}. Fix an invariant splitting $E=E_1\oplus E_0$.
Here $E_1$ is the moving part, $E_0$ the side on which rotations
will have sublinear entropy. The \emph{color} of a word is
$(p_w,r_w,U_w|_{E_0})$. Denote its entropy at length $a$ by
$C(a)$. Assume $\inf_{a\ge1}C(a)/a=0$.
Write $F^1$ for the component of $F$ with values in $E_1$ and
$P^0$ for the component of $P$ in $E_0$. We use fixed orthonormal
coordinates on the ambient space, including for the columns
of the linear part of $F^1$.

\subsection{The required tests}\label{tests}
Say $y$ is close to $x$ at $j$ if their scalars are equal and
$4^j\|F_x-F_y\|\le(d+1)^2$. For even $L$, a packet about $x$ is
the set of words close to $x$ at $j+L/2$. Call two packets
apart if \emph{some} pair $u,v$, one in each packet, has
\[
              4^j |F_u^1-F_v^1|_\infty> e^{-128\tau L}
\]
in the indicated coordinates. Choose independent words
$W_n,G,Y$ of lengths $n,g,m$. The single observation is
\begin{equation}\label{eq:lens}
        \cO=(G,[B_{W_n GY}]_t),\qquad n l_+\le t\le m l_-.
\end{equation}
We need constants $\tau>0,L_0$ with this property: for every
$A>0$ and all sufficiently large $n$ we can take
$g,j_0=o(n)$ so that for any finite horizon $T$ some $t,m$
work simultaneously for
\[
 j_0\le j<j_0+T,\qquad L_0\le L\le A(1+\log(n+3)),\quad L\ \text{even}.
\]
The tests are as follows. Given $x$ and a list of at most
$e^{16\tau L}$ centers close to it at $j$, there is an event
of $\cO$ with probability
\begin{enumerate}
\item at least $1/2$ under every word of the packet about $x$;
\item at most $e^{-32\tau L}$ under every word of a listed
packet apart from that of $x$.
\end{enumerate}
Only the
\emph{event} may change between tests, not the observation.

\subsection{Alternating refinements}
Take $n$ a multiple of $a$. Initially give the colors of all
$a$-blocks, then a grid on the parameters at scale $4^{-j_0}$.
This costs at most
\begin{equation}\label{eq:start}
                (n/a)C(a)+L(n)+O(1+j_0).
\end{equation}
Indeed the colors already give the full scalar, rotations range
over a bounded set and $[P]$ is the natural reading.
Refine each scale by a factor of four. First answer for $F^1$,
then for $P^0$, keeping all old answers. Each coordinate
diameter after a level is at most the scale; the arity per
step is bounded by a constant. Equal colors and equality of
all answers eventually determine the exact affine map.
Only finite trees are needed since there are finitely many
words. We may extend a tree past this point at zero entropy cost.

Here is how the thresholds of the cuts are chosen.
Proposition~\ref{prop:disp} supplies weights $w_j(x)\ge0$ with
$\sum_j\E w_j(W_n)=o(n)$ and, whenever the probability and
scalar agree and $4^j\|F_x-F_y\|\le (d+1)^2$,
\begin{equation}\label{eq:ticket}
          \sqrt{4^j\|F_x-F_y\|}\le w_j(x)+w_j(y).
\end{equation}
Indeed cover each annulus at level $k$ and give a covered
endpoint a constant times $2^{j-k}$ at every $j\le k$.
Enlarging the annuli by a bounded factor permits rounding
between base $e$ and base four.

At a moving cut sample two words independently given their
common parent, the parent itself sampled by mass. For a
threshold separating a coordinate pair at scaled distance
$x>0$, charge $1+x^{-1/2}$. A uniform shift separates the pair
with probability $O(x)$, so some shift has total mean charge
$O(\E w_j)$ by \eqref{eq:ticket}. Use such a shift at each
cut. Write $R_j$ for the resulting mean charge, summed over
the bounded number of thresholds. Thus
\begin{align}
 \sum_j R_j&=o(n),\label{eq:receipt}\\
 \pr(\text{different moving children, scaled moving distance}
                \le u)&\le\sqrt u\,R_j. \label{eq:near}
\end{align}
Moreover $R_j$ is bounded by an absolute system constant.

There may be no useful lower bound on the smallest nonzero
parameter distance. Nevertheless only polynomially many
levels can have a nontrivial moving cut \emph{anywhere} in
the tree. Any separated pair has conditional pair weight at
least $p_xp_y\ge e^{-O(n)}$, so the charge bound forces a
witness coordinate distance between $4^{-j}e^{-O(n)}$ and
$4^{-j}$. All these coordinate differences are integer
combinations of polynomially many monomials of degree
$O(n)$ in a fixed finite set of real parameters, with
coefficients bounded by $e^{O(n)}$. This follows by writing
the affine recurrences in coordinates, including the
reciprocal contractions among the parameters. Select a maximal subset of the levels
spaced by a sufficiently large constant times $n+1$ and
take one witness difference per selected level. Their
magnitudes decrease by at least a factor four, so all
subset sums are distinct. Yet all subset sums have a
polynomial number of bits of coefficient data: even the
number of possible witness differences is at most exponential
in $n+1$ by counting pairs of words. Taking logarithms
bounds the number of selected levels. Maximality loses only
a further factor $O(n+1)$. This argument needs
no arithmetic independence.

\subsection{The side translations}
Fix a replication count $k$. Given the block colors,
take $k$ independent words and let $\Sigma$ be the sum of
their $P^0$ values. Then
\begin{equation}\label{eq:sumcode}
            H(\Sigma\mid\text{block colors})
                    \le (n/a)|\A|^a\log(k+1).
\end{equation}
Indeed each block contributes its normalized translation
multiplied by the preceding rotation and divided by the
subsequent scalar. Both multipliers on the side are common
to all copies. The multiplicities at each block position
suffice. In particular the record is common to the copies,
not another observation for each of them.

Run the refinements in parallel on all copies. Giving
$\Sigma$ reduces the sum of their conditional entropy costs
by at most \eqref{eq:sumcode}. Before giving it, the side
costs are exactly $k$ times the one-copy costs. With the
sum given, bound the cost of each side threshold from the
corresponding one-dimensional sum. We recall the following estimate of
Kittle and Kogler \cite[Lemma~2.2]{KK}. For independent
finitely supported real $A,B$, with independent copies denoted
by primes,
\begin{equation}\label{threshold}
 \int_{\R} H(\ind_{\{A\le a\}}\mid A+B)\,da
                \le C\sqrt{\E|A-A'|\E|B-B'|}.
\end{equation}
For completeness put $F_A(t)=\pr(A\le t)$ and
$T_A(u)=\pr(A'>A+u)$. At $u>0$, $Z=F_A(A+u)$ satisfies
$\pr(Z\le v)\le v$ and $\E(1-Z)=T_A(u)$. Hence
$\E\sqrt{(1-Z)/Z}\le C\sqrt{T_A(u)}$ by Cauchy--Schwarz
on $Z\ge1/2$ and integration of $v^{-1/2}$ on a bottom
quantile of size at most $2T_A(u)$ on the complement.
Given $s=A+B$, predict the two outcomes with weights
\[
 F_A(a)(1-F_B(s-a)),\qquad (1-F_A(a))F_B(s-a).
\]
The mean log loss bounds the conditional entropy. At $a=A+u$,
the loss is
\[
    \log\left(1+\frac{1-F_A(A+u)}{F_A(A+u)}
                   \frac{F_B(B-u)}{1-F_B(B-u)}\right).
\]
Except for finitely many $u$ its expectation is at most
$C\sqrt{T_A(u)T_B(u)}$ by independence, the quantile
estimate also for $-B$, and $\log(1+x)\le C\sqrt x$.
Reflection handles the other side. Integration and
$\int_0^\infty T_A(u)\,du=\E|A-A'|/2$ give \eqref{threshold}.

Apply \eqref{threshold} with $X$ in place of $A$ and $Y$ in place
of $B$, where $X$ is one coordinate and
$Y$ the sum for the other copies, conditional on the
previous answers but \emph{before} conditioning the law
on $\Sigma$. The mean length of each coordinate difference
in scaled units is bounded by \eqref{eq:ticket}. For a
fixed $k$ one can thus select the side shifts with total
extra cost $o_k(n)$. More explicitly, conditional on the preceding
answers for all $k$ copies they are still independent, since the
cuts are functions of one copy at a time. For a fixed coordinate,
working in scaled units, the threshold integral is bounded by a constant
times the sum of the $k$ conditional mean pair distances, by
$\sqrt{xy}\le(x+y)/2$ and the triangle inequality for the other
$k-1$ coordinates being added. Integrating the shift of a grid
of mesh $1/4$ sums these bounds with a factor four. Averaging the
parents recovers the original marginals of the words. Subadditivity
permits charging all copies even though their answers need no longer
be independent given $\Sigma$. The decreases in entropy caused by
giving $\Sigma$ are the decreases of the remaining conditional entropy
of $\Sigma$ itself, by symmetry of mutual information; intervening
moving queries can only reduce it. If $S_0$ denotes the one-copy total side costs,
then
\[
              k S_0\le(n/a)|\A|^a\log(k+1)+o_k(n).
\]

\subsection{Charging a rare moving child}
Let $S_1$ be the moving costs and $Q_0$ the full initial
record. We claim
\begin{equation}\label{eq:tree}
 S_1\le C\left(I(W_n;\cO\mid Q_0)+S_0+\sum_j R_j+1\right).
\end{equation}
Here $C$ is independent of $n,a,k$. We give the details since charging
a look-ahead separately at each step could cost an extra logarithm.

Count the two answers at a scale (moving, then side) as two steps,
whatever their arities. Extend the tree with deterministic steps
when necessary. Let $p_i$ be one minus the largest child
probability at the current parent, let $q_i$ be the probability of
the child selected at step $i$, and set $J_i=-\log q_i$. Then
\[
             \E\sum_i p_i\le S_0+\sum_j R_j=:\mathcal B .
\]
Indeed $p_i$ is at most the disagreement probability of two
independent answers. On side steps this probability is at most
the entropy, and on moving steps it is paid by the charge $R_j$.

At a moving step with parent $C$ at scale $j$ consider a child
$v$ of conditional probability $q>0$. Put $u=\lceil-\log q\rceil$.
It suffices to deal with $u$ above a large fixed constant and below
$C'\log(n+3)$ for a large fixed $C'$. The most probable child
contributes at most $p_i$ to the conditional entropy and the other
children with bounded $u$ contribute $O(p_i)$. At a single depth,
bounded arity makes the total cost of the large-$u$ tail
$O((n+3)^{-C'}\log(n+3))$. Only polynomially many depths have
nontrivial moving cuts, so this tail costs $O(1)$ altogether.

Take $0<\kappa<\tau$ and an even integer $A_0>16/\kappa$.
Look ahead $L=A_0u$ steps \emph{including} the present step,
ending at scale $j+L/2$. The range of tests in Section~\ref{tests}
suffices by taking its constant $A$ large enough. Write $\nu$
for the conditional word law at $C$. Keep all descendants of
$\nu$-mass at least $e^{-\kappa L}$ at the end of the look-ahead,
and write $T$ for the union of the others. With $\eta>0$ to be
chosen small, discard a branch from testing if any of
\begin{align}
       \nu(T\mid v)&\le1/8,\label{truefreq}\\
       \nu(T)&\le e^{-\eta L},\label{falsefreq}\\
 \pr\{W'\notin v,\ 4^j|F_W^1-F_{W'}^1|_\infty
                        \le e^{-128\tau L}\}
                   &\le e^{-2\kappa L}\label{nearprob}
\end{align}
fails, where $W,W'$ in the last line are independent with
respective laws $\nu(\cdot\mid v)$ and $\nu$. We show that
all the discarded branches cost $O(\mathcal B)$.

First, by bounded arity
\[
       \E(e^{J_i/2}\mid\text{history})\le1+C_0\sqrt{p_i}.
\]
Here $C_0$ is a fixed constant. For any run of at most $L$ steps,
conditional on its initial history, this gives
\begin{equation}\label{run}
 \pr\left\{\sum J_i\ge\kappa L/2,\quad
             \sum p_i<cL\right\}\le e^{-c'L}
\end{equation}
for some $c,c'>0$. Indeed the product of the ratios of the random
variables $e^{J_i/2}$ to the displayed upper bounds has expectation
at most one, and $\sum\sqrt{p_i}\le\sqrt{L\sum p_i}$.
Also, except on mass $O(e^{-L})$, all runs from the same start
of lengths $m\ge L-1$ have surprise at most $C_1m$, by the
constant bound on the conditional moment and geometric summation.

If \eqref{truefreq} fails, then on $T$ the surprise \emph{after}
the specified child over the next $L-1$ steps exceeds
$\kappa L-u\ge\kappa L/2$. By \eqref{run} after that child,
with conditional probability at least $1/16$ given the child
we have both
\begin{itemize}
\item $\sum_{r=i}^{i+L-1} p_r\ge cL$;
\item all runs starting at $i+1$ with length $m\ge L-1$ have
surprise at most $C_1 m$.
\end{itemize}
Mark this occurrence on these paths. On any one path, the union
of the marked intervals $[i,i+L)$ has length at most
$3c^{-1}\sum_i p_i$, by selecting disjoint intervals in decreasing
order of length and tripling them. On a connected component of
this union, apply the second property at its earliest marked
start. The first surprise is at most $u$ and the rest costs at
most $C_1$ times the component length. Hence the sum of the
marked surprises is $O(\sum_i p_i)$ pathwise. Taking expectations
and using the probability $1/16$ proves the claim for
\eqref{truefreq}. The component argument avoids paying for the
same run separately at several look-ahead lengths.

Choose $0<\eta<\min(c'/2,1/(2A_0))$. If \eqref{falsefreq} fails,
apply \eqref{run} at the parent to obtain
\[
       \E\left[\sum_{r=i}^{i+L-1}p_r\,\middle|\,C\right]
                     \ge (c/2)L e^{-\eta L}.
\]
Since $qu\le e^{1-u}u$, the cost $qu$ is at most
$O(e^{-u/2})$ times this conditional expectation. At fixed
$u$ each step occurs in at most $L$ such runs per path, up to
the bounded arity. The sum of $Le^{-u/2}$ is finite.
Finally, for children failing \eqref{nearprob}, multiply the
failed inequality by $q$ and sum at fixed $j,u$ with the parent
probabilities. By \eqref{eq:near} the total entropy cost of
those children is at most
$u e^{(2\kappa-64\tau)L} R_j$, again summable in $u$.

For a branch still to be tested, all words in the parent are
close to one another at $j$ and each descendant lies in the
packet of any one of its words. There are at most $e^{\kappa L}$
kept descendants. Take a representative center from
each kept descendant and use the union of the tests for
kept descendants inside the child. Its probability given
the child is at least $1/3$. Under the parent it is at most
\[
               q+e^{-\eta L}+ e^{-\kappa L}
                         +e^{-(32\tau-\kappa)L}.
\]
Indeed charge the outside tail just once. For the kept
alternatives one may replace the union by the sum weighted
by the true descendant masses times $e^{\kappa L}$.
Pairs not apart are covered by the third exception bound;
apart pairs use the test. By binary data processing, the
relative entropy of the observation law given the child
against the parent is at least $c'u$ for all sufficiently
large $u$. Summing with the child probabilities and using
the information chain rule proves \eqref{eq:tree}.
The tests do not enter the tree history: $G$ and $Y$ are
fresh at every node even though the same observation is used
for all charges.

By \eqref{eq:survey}, $I(W_n;\cO)\le ns+C+g H(p)$.
Conversely, given the scalar and the observation one can
list the natural label with bounded ambiguity. The initial
record knows that scalar and predicts this label up to a
bounded list, so
$I(Q_0;\cO)\ge L(n)-C$. Thus the conditional information
in \eqref{eq:tree} is $o(n)$. Combine with
\eqref{eq:start}, let $n\to\infty$ through multiples of $a$
and then $k\to\infty$. This gives
\[
                     h_0-s\le C(a)/a .
\]
Taking the infimum proves \eqref{eq:strict} once the splitting
and tests have been constructed.

\section{Rotation estimates without a structural hypothesis}\label{rot}

Let $K$ now denote the closed subgroup of $O(E)$ generated by
the $U_a$. Invariant subspaces are exactly the $K$-invariant ones.
We need a normal subgroup $H$ of $K$ with two features:
on one summand of $E$ small elements of $K$ commute, while
on the other we can produce many displacements using small
elements of $H$ and compare the displacements by a short
random word. We give the argument since a net in a group
does not by itself imply the required mixing.

\subsection{Tangent directions and the splitting}
For a closed subgroup $J\subset O(E)$ let $\mathfrak j$ consist
of limits of $(g_i-I)/t_i$ with $g_i\in J$ and $t_i\downarrow0$.
Every such tangent $X$ is skew and for every $t\ge0$ there is
a $g\in J$ with
\begin{equation}\label{eq:path}
 \|g-I-tX\|\le(t\|X\|)^2 ,
 \qquad gY=Yg\quad\text{whenever }XY=YX .
\end{equation}
Take powers of the approximants, using telescoping to compare
with the linear term. More explicitly, if $g_i=I+t_iX+o(t_i)$,
then $g_i^{\floor{t/t_i}}\to\exp(tX)$ by the exponential limit
and telescoping; integration of $\exp(uX)X$ and orthogonality
give the stated error and the power series gives commutation. Products, inverses
and scaling now give the vector space properties. Conjugation
by any normalizer preserves this space. Normalized secants
$(g-I)/\|g-I\|$ approach the unit ball of tangents uniformly
as $g\to I$ in $J$, by compactness.

There is an $r>0$ such that each $g\in K$ with
$\|g-I\|\le r$ commutes with \emph{every} matrix centralizing
$\mathfrak k$. Indeed, for such a matrix $Y$ minimize
$\|u-I\|$ over $u\in K$ with $uYu^{-1}=gYg^{-1}$.
If the minimum is small but positive, approximate $u$ by
\eqref{eq:path} in the direction of a nearby tangent.
Right multiplication by the inverse of that approximation
preserves the conjugate of $Y$ but reduces the distance to
the identity, a contradiction.

Let $J$ be the subgroup generated by this neighborhood
and $H=\overline{[J,J]}$. The subgroup $J$ is open, closed
and normal in $K$; $H$ is closed and normal. We claim
\begin{equation}\label{eq:heart}
             Y\in\mathfrak h,\quad [Y,\mathfrak h]=0
                      \quad\Longrightarrow\quad Y=0.
\end{equation}
First $Y$ centralizes $\mathfrak k$. For $X\in\mathfrak k$ and
$g\in H$ as in \eqref{eq:path} for $Y$, the difference
$\ad_g X-X$ belongs to $\mathfrak h$ by taking commutators
and using normality. Hence $g$ fixes that difference under
conjugation. Its iterates would give unbounded linear drift
unless the difference vanishes. Taking the first-order
limit shows $[Y,X]=0$. Thus $J$ commutes with $Y$.
If $Y\ne0$, its complexification has a nonzero eigenvalue.
On the corresponding nonzero eigenspace the determinant of
the $J$-action is a character, trivial on $H$. Its derivative
on $Y$ is the trace there, namely the eigenvalue times the
multiplicity, a contradiction.

Set $E_0=\bigcap_{X\in\mathfrak h}\ker X$ and $E_1=E_0^\perp$.
They are $K$-invariant. Sufficiently small elements of $H$
fix $E_0$: apply the centralizer observation within $H$ to
rank-one matrices $vv^*$ with $v\in E_0$, and exclude the
negative sign by proximity to the identity. The commutator
of two sufficiently small elements of $K$ is such an element.
Thus the small elements of $K$ commute on $E_0$. A finite
net in $K$ now gives polynomially many possible actions of
$n$-words on this side. To see this, at each letter round
the new product of the current net state and letter to a
net point, recording the small correction on the left.
Only finitely many corrections occur. Their multiplicities
and the last net point determine the action on $E_0$. The
color includes two further scalar products, both determined
by letter counts. This proves $C(n)=O(\log(n+1))$.

\subsection{Arbitrarily fast geometric refinement}
Fix $r_0>0$. The differences $\ad_g Y-Y$, $Y\in\mathfrak h$,
$g\in H$, $\|g-I\|\le r_0$, span $\mathfrak h$. In fact
the same span contains such differences for the subgroup
generated by the small elements, by telescoping.
Average $\ad_g X$ over this compact open subgroup using
normalized Haar measure. The average lies in $\mathfrak h$
and commutes with all small elements, hence with all
tangents. It vanishes by \eqref{eq:heart}. Thus $X$ lies
in the asserted span. Taking a basis shows that every
unit tangent is a sum of at most $d^2$ such differences
with $\|Y\|\le C_{r_0}$.

Fix any factor $0<\lambda<1$. Given a sufficiently fine
$\delta$-net in $H$ represented by words of length at most
$B$ in a symmetric set of moves, a $\lambda\delta$-net costs
at most $(4d^2+1)B$. Indeed an error of size $t\le\delta$
has, to error $o(t)$, the form $I+tX$ for a tangent of norm
at most one. For each term of the decomposition take $h$
as in \eqref{eq:path} for $Y$ at $t$. Replace $g,h$ by
net approximations $u,v$. Then
\[
   \|uvu^{-1}v^{-1}-I-t(\ad_g Y-Y)\|
                   \le 2r_0\delta+C_{r_0}\delta^2 .
\]
This follows by subtracting the two products $uv$ and $vu$:
the error linear in the approximation of $h$ is multiplied
by the size of $g-I$. Multiplying these commutators adds
only $O_{r_0}(\delta^2)$ further error. Choose $r_0$ first
and then the initial mesh.

We use as moves ratios $U_x^{-1}U_y$ with a common fixed
word length $b$ and equal scalar $r_x=r_y$. They supply
any required initial net by taking $b$ large enough.
Indeed positive rotation words and their inverses are each
dense in $K$ by compactness. Inverses lying in the open $J$
are dense there, and the commutator
$(VU)^{-1}(UV)=U^{-1}V^{-1}UV$ is a ratio of equal-scalar
words. A common prefix pads the two lengths without changing
the ratio. Products of these commutators are dense in $H$.
Consequently for any $R_0,\eta>0$ one can fix $b,B$ so that
a net of mesh $e^{-R_0 t}$ in $H$ costs at most $B e^{\eta t}$
moves, for every $t\ge0$. Choose $\lambda$ sufficiently small
before iteration.

\subsection{Mixing with the actual scalar retained}
For $P,C>0$
there exists a fixed $b$ such that for all large $t$,
$G$ a word of $b\lceil e^{t/2}\rceil$ letters, $u\in H$ and
any $|F|\le1$ with $F(r,\cdot)$ $e^{Pt}$-Lipschitz,
\begin{equation}\label{eq:mix}
 \left|\E F(r_G,U_G^{-1})-\E F(r_G,U_G^{-1}u)\right|
                         \le e^{-Ct}.
\end{equation}
No regularity in $r$ is required.

Here are details of the energy argument. For a fixed function
$F_0$ on $O(E)$ subtract its left $H$-average
$\int_H F_0(hx)\,dh$ to obtain a centered function $f(x)$. On each independent $b$-block apply
\[
             f\mapsto \E(f(U_x^{-1}\,\cdot)\mid r_x)
\]
with the block scalar sampled according to its true law.
Centering is preserved by normality along the action of $K$.
Lipschitz constants do not increase. For energy
$\|f\|_2^2$ with normalized Haar measure on $O(E)$,
the expected energy drop is the integrated conditional
variance. Hence for each move, squared $L^2$ displacement
is at most a fixed multiple of this drop: the corresponding
pair of words occurs with fixed positive weight. A product of
$M$ moves has squared displacement at most $C_b M^2$ times
the drop by telescoping. Compare all $u\in H$ using the net
with $M\le B e^{t/8}$ and mesh $e^{-(P+C')t}$, then average
over $H$. Centering bounds the energy by
\[
            C_b B^2 e^{t/4}\cdot\text{drop}+O(e^{-2C't}).
\]
Iterating $\lceil e^{t/2}\rceil$ blocks makes the mean
centered energy exponentially small with any prescribed
exponent by choosing $C'$ sufficiently large. A cover of
$O(E)$ by $O(\delta^{-O_d(1)})$ balls and the Lipschitz
bound convert this to a pointwise estimate: bound the
square at a point by the energy times the covering number
plus $O(e^{2Pt}\delta^2)$. This conversion is done with
a new choice of precision before fixing $C'$.
Finally one may multiply by any bounded function of
the block scalars. To allow different tests for different
\emph{total} scalars, sum over their polynomially many
values, increasing the requested exponent in advance.
This proves \eqref{eq:mix}.

\section{Detecting the moving parameters}\label{det}

We prove the tests of Section~\ref{tests}. Put
\[
             h=L(\log4)/4,\qquad s_1=e^{-h},\qquad
                s_1^2=4^{-L/2}.
\]
In this section $L$ is even and sufficiently large. Let
$G=wr$ where $w$ has length $\lceil e^{t_0/2}\rceil$ and
$r$ has length $b\lceil e^{t_0/2}\rceil$, with
$t_0=1+\log(n+3)$. The constant $b$ will be chosen by
\eqref{eq:mix}. Thus $g=O(\sqrt n)$. Take
$j_0=\lceil g l_+/\log4\rceil$; in particular
$a=j\log4+\log r_G\ge0$ at every relevant $j$.
For a given horizon use $t,m$ so large that
\[
 t\ \ge\ n l_+ + j\log4+2h,\qquad
 m l_-\ \ge\ \max(t,a+2h+4l_+)
\]
throughout the finite range. The purpose of $G$ is to
turn a small difference in moving parameters into a
displacement that can be tested against the suffix law.

\subsection{A list of likely suffix cells}
For the moment fix $a$ and write $X=e^a B_Y$ for $Y=W_m$.
Count fine cells of side $s_1^2$ conditional on the unit
cell of $X$. A realization is $A$-heavy if the conditional
mass of its fine cell is at least $e^{-A}$. Say that a
point reaches the list if it is within $C s_1^2$ of an
$A$-heavy realization for a fixed constant $C$. We use
\[
       A=(2D_*+\delta)h,\qquad B=(2D_*+2\delta)h,
\]
where $\delta$ is fixed sufficiently small. There are at
most $e^A$ listed fine cells per unit cell. The following
bounds hold uniformly in $a$:
\begin{align}
 \pr(X\text{ not }A\text{-heavy})&\le1/8,\label{eq:typical}\\
 \pr(X\text{ not }B\text{-heavy},\
       X+z\text{ reaches the }A\text{-list})
                 &\le C' e^{A-B}\qquad(z\in E).\label{eq:rare}
\end{align}
The second follows by conditioning on a unit cell. Its
translate reaches only boundedly many unit cells; each
listed fine cell costs a bounded number of possible fine
cells in the original unit cell.

For the first, the mean conditional surprise is at most
$(2D_*+\eps)h+C_\eps$ by \eqref{eq:increment} and grid
comparison. For each $\eps>0$ the mass of the
$(2D_*-\eps)h$-heavy list tends to zero. Indeed stop at
the first crossing of duration $a$. Conditional on the
prefix, $X$ lies in a ball of bounded radius and the remaining
copy has scale between $e^{-l_+}$ and $1$.
By \eqref{eq:light} at depth $2h$, apart from one
exponentially small deletion, each listed cell costs at
most $e^{-2h(D_*-\eps/4)}$. This beats the size of
the list. Comparing this lower tail estimate with the
mean, with $\eps$ small relative to $\delta$, proves
\eqref{eq:typical}. The stopped copy may always be
formed with another $m$ fresh letters and truncated at
total length $m$; the discrepancy is $O(s_1^2)$ in
magnified coordinates.

\subsection{Moving a likely list off itself}
Fix a bound $R_0$ on $|z|$. Suppose its $E_1$ component
has norm at least $e^{-\delta h}$. There is a unit-norm
or smaller tangent $X_0\in\mathfrak h$ with
$|X_0 z|\gtrsim e^{-\delta h}$ by the definition of
$E_0$ and compactness. By \eqref{eq:path} there are
$N\ge e^{(1-2\delta)h}$ elements $g_i\in H$ with
\[
             g_i z=z+c_i v+O(R_0 s_1^2),
        \quad v=X_0z,\quad 0\le c_i\le s_1 .
\]
Take the points $c_i v$ spaced by more than $Q s_1^2$
with $Q$ an arbitrarily large fixed constant.
The same arc will be used for every possible scalar of
$r$ in the word $G$.

For any fixed orthogonal $U$, take $i$ uniform and
independent. The probability that $X+U g_i z$ reaches
the $B$-list is $O(e^{-ch})$ for some $c>0$. We detail
the three factors in the estimate. After the first
stop at $a$, stop again on accumulating a further $h$.
Conditional on the first prefix the possible unit cells
are bounded in number. For a target ball of radius
$C_1s_1^2$, we have:
\begin{enumerate}
\item The second prefix must position the scene within
$O(s_1)$ of the target translated by $-Uz$. The entire
remaining suffix has this diameter. Apply the ambient
estimate \eqref{eq:light} at depth $h$. Retain only
second prefixes for which at least half the continuations
are good for that estimate. The loss is exponentially
small, once for the whole list, and the mass of eligible
retained prefixes for this ball is at most
$2e^{-(D_*-\delta)h}$.
\item For a fixed second prefix, project away the line
$\R Uv$. All the $c_i$ disappear. Undoing the prefix
similarity, a hit requires a ball of radius $O(s_1)$
in the new transverse coordinates. By \eqref{eq:light},
shrinking $\rho$ first to keep the exponent strictly admissible,
the cost is at most $e^{-(D_*-1+\rho)h}$ after deleting
an exponentially small mass. This deletion can depend on
the prefix and direction but is common to the entire
target list there.
\item For each fixed suffix at most one $i$ succeeds,
by the chosen spacing. Its cost is at most
$e^{-(1-2\delta)h}$.
\end{enumerate}
Multiplying, then summing over at most $O(e^B)$ targets,
gives $O(e^{-(\rho-5\delta)h})$. The two deletions were
not multiplied by the list size. This is the reason for
using one good piece for all centers in \eqref{eq:light}.
All estimates allow a fixed enlargement of the hit radius.

Now $U=U_r^{-1}$, and $a$ may depend on the scalar
$r_r$ of the second word $r$. The comparison \eqref{eq:mix}
allows one to replace $U_r^{-1} z$ by $U_r^{-1}g_i z$
in bounding the probability of a hit. More explicitly,
for fixed suffix and scalar, majorize the hit indicator
by one decreasing linearly to zero at an additional
$s_1^2$ of distance. This costs $O(R_0 s_1^{-2})$ in
Lipschitz constant. Since $L\le A_0'(1+\log(n+3))$
for a prescribed $A_0'$, one can set $P,C$ in
\eqref{eq:mix} to absorb this and make the additive error
$O(e^{-ch})$. Average over $i$ and use the preceding
bound for each realized scalar and rotation. We obtain
\begin{equation}\label{eq:confusion}
 \pr\{X+U_r^{-1}z\text{ reaches the }B\text{-list}\}
                           \le e^{-c' h}.
\end{equation}
The exponent $c'>0$ can be chosen before the bound on
$L/\log(n+3)$; the block length $b$ may depend on that
bound.

\subsection{Returning to the actual observation}
Fix centers $x,y$ close at $j$. With the first word $w$
define the bounded vector
\[
 z=U_w^{-1}U_y^{-1}
          \left(4^j(F_x-F_y)(B_w)\right).
\]
If the two packets are apart, then
$4^j\|F_x^1-F_y^1\|\gtrsim e^{-128\tau L}$, since changing
the centers to packet elements costs only $O(s_1^2)$
and $\tau$ is chosen sufficiently small. By full affine span,
for every $\gamma>0$ there are $c,C>0$ such that for any
affine parameter $P$,
\begin{equation}\label{eq:avoid}
   \pr\{|P(B_w)|<e^{-\gamma h}\|P\|\}\le e^{-c h},
                       \qquad |w|\ge C h .
\end{equation}
Indeed test successive fixed-length blocks with the
uniform probes from Section~\ref{disp}. The norm of
$P\circ f_u$ is bounded below by a fixed positive
multiple of $\|P\|$ for the finite set of probe words,
by invertibility. Over a sufficiently small positive
multiple of $h$ blocks every successful probe still suffices.
Failure throughout has exponentially small probability.
Apply this to the moving component, with $\gamma<\delta/2$
and sufficiently small $\tau$. Invariance of $E_1$ gives
the active lower bound for $z$ outside an exponentially small
event. This justifies \eqref{eq:confusion} for the random
displacement after fixing $w$.

Suppose the same observation is explained by a word in the
$x$ packet with suffix $p$ and one in the $y$ packet with
suffix $q$. Then
\begin{equation}\label{eq:clash}
       |e^a B_q-(e^a B_p+U_r^{-1}z)|\le C s_1^2.
\end{equation}
In fact multiply the observed positions by $4^j/r_x$.
The grid error is $O(s_1^2)$ by the choice of $t$, as
are both packet changes. In evaluating the difference
$4^j(F_x-F_y)$ one may replace the input $f_G(B_p)$ by
$B_w$ at this cost because $r_w\le s_1^2$ and the scaled
linear difference is bounded. Cancel the common terms
and undo $U_y U_w U_r$ to get \eqref{eq:clash}.

Accept an observation if an $x$-packet word with an
$A$-heavy suffix explains it, but no listed apart packet
with a $B$-heavy suffix does. Under a true packet word,
\eqref{eq:typical} and \eqref{eq:confusion} give acceptance
at least $1/2$ by a union bound over the list. Under a
word of a listed apart packet, acceptance requires its
own suffix to be non-$B$-heavy but within the translated
$A$-list as in \eqref{eq:clash}. The probability is at
most $C'e^{-\delta h}$ by \eqref{eq:rare}, even at fixed
$G$. Choose $\tau>0$ small compared with all the fixed
exponents and then $L_0$ large. These are the required
tests. Together with Section~\ref{tree}
they finish \eqref{eq:strict}, so $D_*=D_p$ in
\eqref{eq:formula} and the minimum is attained.

\section{From finite words to a probability measure}\label{measure}

On the product of countably many copies of $\A$, let
$\Pi(\omega)=\lim_n B_{\omega|n}$. The error at prefix $w$
is at most $Rr_w$. Independence gives the fixed-point equation
for its law. Conversely, iterate that equation for any
probability solution and test against a bounded continuous
function. For every initial point $x$, $f_{\omega|n}(x)$
converges to $\Pi(\omega)$. Bounded convergence first over
words and then over $x$ proves uniqueness without a moment
assumption.

For $a<D_*$ choose $a<k<D_*$. By \eqref{eq:light} and the
coding error bound, at each large depth $t$ one can keep
all but $O(e^{-ct})$ of the coding probability so that
each ball of radius $3e^{-t}$ has retained mass at most
$O(e^{-kt})$. The centers where the \emph{whole} measure
of the $e^{-t}$-ball exceeds $e^{-at}$ have mass at most
\[
                  O(e^{-ct}+e^{-(k-a)t}).
\]
For instance take a maximal disjoint family of such balls.
Its size is bounded by $e^{at}$ and the tripled balls cover
all bad centers. This proves the needed lower local exponent
at square depths by summability.

Conversely, for $b>D_*$ take an attaining kernel $V$.
Choose a fixed block length $m$ so large that
\[
       \alpha=m\chi-1>0,\qquad
       H_V(m)+1<(b-\dim V)\alpha .
\]
Among $n$ independent such blocks, except for probability
$O_m(1/n)$, the total duration is at least $n\alpha$ and
the tuple of their exact quotient labels has surprise at
most $n(H_V(m)+1)$. These two finite variance estimates
give at most $\exp(n(H_V(m)+1))$ relevant tuples.
For a fixed tuple the resulting points lie in a tube of
radius $O(e^{-n\alpha})$ around a translate of $V$ and in
a fixed bounded region. It takes $O(e^{n\alpha\dim V})$
boxes of diameter $O(e^{-n\alpha})$ to cover this part.
A box meeting the set of centers with mass below
$e^{-bn\alpha}$ in a sufficiently large constant multiple
of that radius costs at most $e^{-bn\alpha}$ in mass.
Thus the bad probability is $O_m(1/n)+O(e^{-c n})$.

Take $n$ through the squares and use Borel--Cantelli.
The ratios of consecutive square depths tend to one;
monotonicity of ball mass now gives the bounds at all
sufficiently small radii. A countable squeeze proves the
almost sure limit. Finally a uniform small-ball upper bound
on a positive part of any positive set gives the Hausdorff
lower bound; uniform lower bounds on countably many pieces
of full total measure give the reverse bound by packing.
In detail, for each exponent strictly below $D_*$ divide the
full-measure set of the local upper mass bound according to the
integer depth from which it holds. A positive outer mass set
meets one such piece in positive outer mass; sums over a cover
by small balls then give the dimension lower bound. For an exponent $b$
strictly above $D_*$ use instead the local lower mass bound. Each
corresponding piece is covered at scale $r$ by $O(r^{-b})$
balls of radius $2r$, by disjoint packing at radius $r$. These
pieces can be taken Borel by testing at countably many radii.
Take their union for each such exponent and then intersect over
a sequence decreasing to $D_*$. This completes the proof of
Theorem~\ref{main}.

\section{A mass comparison on fibers}\label{tool}

Here $\pi:E\to F$ may be any continuous map between Euclidean
spaces. Write $\widehat\lambda=\pi_*\lambda$ for a projected measure.
We first record an elementary substitute for disintegration.

\begin{lem}\label{mass}
Let $X\subseteq E$ be compact, $\mu$ a probability, and $\eta$
a finite Borel measure carried by $X$. Suppose that for some
$\beta,R>0$, for every center $z$, $0<r\le R$ and Borel $T\subseteq F$,
\begin{equation}\label{joint}
   \eta(B(z,r)\cap\pi^{-1}T)\ \le\ r^\beta\,\widehat\mu(T).
\end{equation}
Then $\dd(X\cap\pi^{-1}\{\pi x\})\ge\beta$ at $\eta$-almost every $x$.
\end{lem}

\begin{proof}
Fix $\eps>0$. If $X\cap\pi^{-1}\{y\}$ has dimension below
$\beta$, it has an open ball cover $(B(z_i,r_i))$ with
$0<r_i\le R$ and $\sum_i r_i^\beta\le\eps$. Indeed, take a
countable cover of total $\beta$-cost less than
$\frac12\min(\eps,R^\beta)$. Enlarge each nonempty set to a ball
about one of its points, increasing the power of its diameter by
a strictly positive amount; the sum of these increases can be kept
below the same budget. This also handles singletons.
With $O$ the union of the balls,
\[
                 U=F\setminus\pi(X\setminus O)
\]
is an open neighborhood of $y$. Every $T\subseteq U$ satisfies
$X\cap\pi^{-1}T\subseteq O$. Applying \eqref{joint} and summing
gives $\widehat\eta(T)\le\eps\widehat\mu(T)$ for all Borel such $T$.

For clarity, this local comparison gives a bound for the entire
bad set, not just for one fiber. Put
$\tau=\widehat\eta\wedge(\eps\widehat\mu)$, the greatest measure
below both. It can also be obtained by taking the minimum of the
two densities with respect to their sum. Since the restriction
$\widehat\eta|_U$ is below both measures, the residual
$\widehat\eta-\tau$ vanishes on $U$. Every bad $y$ therefore lies
outside the support of the residual. The complement of this
support is open and null for the residual by second countability;
its $\widehat\eta$-mass is at most $\tau(F)\le\eps$.
Let $\eps\downarrow0$ and pull back. No measurability of a
fiber-dimension function has been assumed.
\end{proof}

The comparison will be available only for measures that depend on
the scale. We use the following version. Put $R_i=\exp(-\alpha i^2)$
for some $\alpha>0$.

\begin{lem}\label{core}
Suppose $\mu$ is a probability carried by compact $X$, and
$0\le\nu_i\le\mu$ with
$\sum_i(\mu-\nu_i)(E)<\infty$. Let $\theta>\beta>0$. Suppose that
for $\mu$-almost every $x$ and all sufficiently large $i$, for every
$z$ with $x\in B(z,R_i)$ and every Borel $T\subseteq F$,
\begin{equation}\label{sq}
   \nu_i(B(z,R_i)\cap\pi^{-1}T)\ \le\ R_i^\theta\,\widehat\mu(T).
\end{equation}
Then $\dd(X\cap\pi^{-1}\{\pi x\})\ge\beta$ at $\mu$-almost every $x$.
\end{lem}

\begin{proof}
For $N\ge1$ put
\[
  \delta_N=\sum_{i\ge N}(\mu-\nu_i),\qquad
  \xi_N=\mu-(\mu\wedge\delta_N).
\]
Then $\xi_N\le\nu_i$ for all $i\ge N$, since
$\mu-\nu_i\le\mu\wedge\delta_N$. The mass discarded from $\mu$
tends to zero. Work with one $\xi_N$.

Let $S_j$ be the set of points $x$ where the hypothesis
\eqref{sq} holds for every $i\ge j$. The union has full
$\xi_N$-mass. Use the restriction $\eta=\xi_N|_{S_j}$,
defined on Borel sets $A$ by $\xi_N^*(A\cap S_j)$ with outer mass
$\xi_N^*$ if necessary. This is a measure by Carath\'eodory
measurability of Borel sets.
For every $i\ge\max(j,N)$ the estimate \eqref{sq} holds with
$\eta$ on the left for \emph{all} centers: either the ball misses
$S_j$ or one can pick an $x$ in their intersection. If
$R_{i+1}<r\le R_i$, then eventually
\[
                    R_i^\theta \le R_{i+1}^\beta < r^\beta
\]
because $\theta i^2\ge\beta(i+1)^2$ for large $i$. Enlarging the
ball to radius $R_i$ gives \eqref{joint} uniformly at small radii.
Apply Lemma~\ref{mass}. The conclusion passes to $\xi_N$ by
countable subadditivity and then to $\mu$ as $N\to\infty$.
\end{proof}

\section{Recovering exact labels on a slice}\label{heavy}

We return to the similarities. Write $\pi=\pi_V$ and $g_u=f_u^V$.
For Theorem~\ref{slices},
the coding law $\mu$ is carried by $X$: start at any point of
$X$ and apply successively longer prefixes, with the first
letter outermost. All the images belong to $X$; their limit
has law $\mu$, by the coding argument of Section~\ref{measure}.

\subsection*{A finite test}

Consider a random prefix with values $w$ in a finite set,
probabilities $p_w$, and maps $f_w$. We will only need a fixed
length, so that
\begin{equation}\label{mix}
                   \mu=\sum_w p_w(f_w)_*\mu .
\end{equation}
This is an identity of measures, not a disjoint decomposition of
the support. Mark each $w$ by a label $k(w)$ so that
$k(v)=k(w)$ implies $\pi f_v=\pi f_w$. The label may retain more
information than the induced map. Write
\[
   q_w=\sum_{v:k(v)=k(w)}p_v .
\]
For any Borel $T\subseteq V^\perp$,
\begin{equation}\label{key}
           q_w\,\mu(f_w^{-1}\pi^{-1}T)\le\widehat\mu(T).
\end{equation}
Indeed, the left side is the contribution of the entire class of
$w$ in \eqref{mix}. This is why the labels will be kept even
when the projected event is much finer than the contraction scale.

Retain a collection $\mathcal G$ of prefixes with
$q_w\ge e^{-L}$ and $r_w\le R$ on $\mathcal G$, and put
$\nu=\sum_{w\in\mathcal G}p_w(f_w)_*\mu$.
Suppose $x\in B(z,R)$ and write $C_X=2+\diam X$. Then
\begin{equation}\label{estimate}
 \nu\big(B(z,R)\cap\pi^{-1}T\big)
    \ \le\ \mu(B(x,C_XR))\,e^L\,\widehat\mu(T).
\end{equation}
To see this, keep only the terms with $f_w(X)$ meeting $B(z,R)$.
Each such $f_w(X)$ lies in $B(x,C_XR)$, since its diameter is at
most $R\diam X$. The sum of the corresponding $p_w$ is thus at most
$\mu(B(x,C_XR))$ by \eqref{mix}, even if the images overlap.
For each term \eqref{key} bounds the probability of the pullback
by $e^L\widehat\mu(T)$. The two estimates multiply.

\subsection*{Choice of blocks}

Fix $V$ and take
\[
       0<\beta<\theta<D_p-h_V/\chi,\qquad
       \theta+h_V/\chi<a<D_p .
\]
If the left side of \eqref{sl} is nonpositive the lower bound
needs no argument. Otherwise, choose an integer $m$ so large that
\begin{equation}\label{choice}
    \alpha=m\chi-1>0,\qquad H_V(m)+1<(a-\theta)\alpha .
\end{equation}
This follows on division by $m$ and passage to the limit. The
number $m$ is now fixed.

Take $n$ independent blocks of length $m$ and write their
concatenation as $w=u_1\cdots u_n$. Label it by
\[
                     k(w)=(g_{u_1},\ldots,g_{u_n}).
\]
Equal labels give equal projected actions. Under the original word
law, both
\[
       -\log q_w=\sum_{j=1}^n -\log\pr(g_{W_m}=g_{u_j}),
       \qquad \ell_w=\sum_{j=1}^n\ell_{u_j}
\]
are sums of bounded iid variables, with means $n H_V(m)$ and
$nm\chi$, respectively. The first identity uses the probability of
the \emph{tuple}, not a count of possible labels. By Chebyshev's
inequality, after deleting total weight $O_m(1/n)$, all remaining
words satisfy
\[
            -\log q_w\le n(H_V(m)+1),\qquad
            \ell_w\ge n\alpha .
\]
Importantly, $q_w$ is still calculated under the original law.

\begin{proof}[Proof of Theorem~\ref{slices}]
Take $n=i^2$ and use the thinned measures above for $\nu_i$.
Their mass losses are summable. For $R_i=e^{-\alpha i^2}$, the
local dimension input gives
\[
          \mu(B(x,C_XR_i))\le R_i^a
\]
at almost every $x$ for all sufficiently large $i$. A fixed factor
$C_X$ is harmless since $a<D_p$: use an exponent strictly between
them and then absorb the constant.
By \eqref{estimate} and \eqref{choice},
\[
 \nu_i(B(z,R_i)\cap\pi^{-1}T)
 \le R_i^a e^{i^2(H_V(m)+1)}\,\widehat\mu(T)
 \le R_i^\theta\,\widehat\mu(T)
\]
whenever $x\in B(z,R_i)$. Apply Lemma~\ref{core} and then take a
countable sequence of $\beta$ increasing to $D_p-h_V/\chi$.
Since $\pi^{-1}\{\pi x\}=x+V$, this gives the lower bound.
The upper bound follows from inclusion in an isometric copy of $V$.
\end{proof}

\section{Two rates on a quotient}\label{tworates}
We now assume $D<\min(d,\sigma)$ and no exact overlaps. Thus $d>0$,
and by the short argument after Theorem~\ref{slices} we already have
$D\ge1$. To prove Theorem~\ref{setthm} we must find a direction
that can be held fixed as we approach dimension $D$.
A system $P$ will consist of finitely many similarities with positive
probabilities, possibly repeated as maps. Write
$\chi_P=\E\ell_w$ for the expected length of one symbol, where
$\ell_w=-\log r_w$. For an invariant $V$ there is a quotient map
$f_{w,V}$ satisfying $\pi_V f_w=f_{w,V}\pi_V$. The label is the
\emph{whole} map: labels of $u,v$ agree exactly when
$f_u(z)-f_v(z)\in V$ for every $z\in E$.
With $w$ a concatenation of $n$ independent symbols, put
\[
  h_P(V)=\lim_n n^{-1} H(f_{w,V}),\qquad
  p_P(V)=\dim V + h_P(V)/\chi_P.
\]
Here $H$ is Shannon entropy. The limit follows from subadditivity.
In contrast, write $[z]$ for the coordinatewise floor in a fixed
orthonormal basis of $E$, and put
\[
 C_w=r_w^{-1} f_w(0),\qquad
 R_n(P,V)=H([\pi_V C_w]\mid r_w),\qquad
 q_P(V)=\dim V+\lim_n\frac{R_n(P,V)}{n\chi_P}.
\]
Set $d_P=q_P(0)$, also for reducible systems. We use the following facts.
\begin{enumerate}
\item For affinely irreducible $P$, its Bernoulli measure is exact
dimensional with dimension $d_P=q_P(0)=\min_V p_P(V)$. Every set of
positive measure has dimension at least $d_P$. These are the
finite-word formula and its measure interpretation in Theorem~\ref{main} and its proof.
The limits defining $q$ exist; the same grid can be used for all
$V$, since changing between orthonormal coordinate grids on a subspace
and the ambient grid costs only $O_d(1)$ in entropy.
\item For invariant $V$, affine irreducibility passes to the quotient
by inverse image. Invariant directions there correspond to invariant
$W\supseteq V$, and the quotient map for $W$ is the same under either
description, up to the natural isometry. Thus
\begin{equation}\label{exact}
        q_P(V)=\min_{W\supseteq V}p_P(W).
\end{equation}
In particular $q_P(V)\ge d_P$, and if $q_P(V)<q_P(W)$ for every
strictly larger invariant $W$, then $q_P(V)=p_P(V)$. If $p_P(0)>d_P$
some nonzero invariant $V$ satisfies $q_P(V)=d_P$.
\item The prices satisfy
\begin{equation}\label{sum}
   q_P(V+W)+d_P\ \le\ q_P(V)+q_P(W).
\end{equation}
Indeed the two projected readings jointly determine the reading
modulo $V\cap W$ up to bounded ambiguity, and either reading
determines the one modulo $V+W$ up to bounded ambiguity. For the
joint assertion invert the pair of projections on $(V\cap W)^\perp$
on its image. The error may depend on $V,W$ but not $n$. Entropy
submodularity conditional on $r_w$ gives the claim on taking limits,
using the dimension identity for $V+W,V\cap W$ and $q_P(V\cap W)\ge d_P$.
\end{enumerate}
We need no choice of minimizer continuous in $V$.

\section{Changing alphabets without changing the directions}\label{plans}

Fix an integer $R\ge 1$ so large that $\|b_a\|\le (1-r_a)R$
for every letter. Then $\|f_w(0)\|\le (1-r_w)R$ for every word.
All systems below use words in the original alphabet $\A$; their
infinite compositions land in $X$.

A \emph{block} $P$ is a random nonempty word $w=w(i)$ specified
by a symbol $i$ of a finite probability space, with an auxiliary
message $m(i)$. The message determines the number of letters of
$w$, and the pair $(m(i),w(i))$ determines $i$. The law is positive
on its alphabet. Write
\[
    c_P=H(i\mid m(i)),\qquad \chi_P=\E\ell_{w(i)}.
\]
Independent concatenation $PQ$, with both messages retained, adds
these quantities. The absence of exact overlaps implies
\begin{equation}\label{credit}
                   h_P(0)\ \ge\ c_P.
\end{equation}
In fact the concatenated map determines the original word. Given all
$n$ messages, one can parse it and recover all $n$ symbols. This
argument works even when different symbols encode the same word.

Call a block a \emph{plan} if
\[
   c_P>D\chi_P,\qquad
   \text{its word list contains some $u$ and every $ua$, $a\in\A$.}
\]
The second requirement recovers precisely the original invariant
directions and preserves affine irreducibility. Indeed, inclusion
under $f_u$ of an affine subspace in itself is equality by dimension;
one may cancel $f_u$ on the left in $f_{ua}$. The same cancellation
works for invariant linear directions. This requirement is achieved
by appending a single independent optional letter (empty or any
$a$, all with positive probabilities), specified by its message.
Its entropy credit is zero and its expected length is bounded.

Every plan satisfies $d_P\le D$, by support on $X$. Now
\eqref{credit} gives $p_P(0)>D$, so some invariant $V$ of dimension
at least one has $q_P(V)=d_P$. We will need this for every plan,
not just for the initial similarity weights.

\subsection*{Concatenating projected readings}
For any finite random word $u$ write
$R(u,V)=H([\pi_V C_u]\mid r_u)$. If $u,v$ are independent, then
for a constant $C$ depending only on $d,R$ we have
\begin{equation}\label{plus}
          R(uv,V)\ge R(u,V)+R(v,V)-C
\end{equation}
for \emph{all} invariant $V$ and all alphabet sizes and word lengths.
To see this, condition on both ratios rather than just their product.
The identity
\[
   \pi_V C_{uv}=r_v^{-1}\pi_V C_u+U_u\pi_V C_v
\]
shows that the joint word's reading determines $[\pi_V C_u]$
up to $O_{d,R}(1)$ possibilities: multiply by $r_v$ and use
$\|f_v(0)\|\le R$. Given $u$ itself it determines $[\pi_V C_v]$
up to $O_d(1)$ possibilities by turning back. Apply the chain rule,
first recovering the reading of $u$, then further conditioning on
$u$ for the second term. This proves \eqref{plus}, including the
case of an optional last letter.

For positive $a,b$ form $M_j$ from
\[
  j!\lfloor aj\rfloor\text{ independent copies of }P,\qquad
  j!\lfloor bj\rfloor\text{ of }Q,
\]
in this order, followed by the optional letter. Divide lengths
and credits by $N_j=j!\,j$. They tend to $a\chi_P+b\chi_Q$ and
$a c_P+b c_Q$. Hence $M_j$ is a plan eventually if
\begin{equation}\label{gain}
       a(c_P-D\chi_P)+b(c_Q-D\chi_Q)>0.
\end{equation}

\begin{lem}[Moving directions]\label{moving}
Suppose \eqref{gain} holds and $V_j$ are invariant with
$\pi_{V_j}\to\pi_V$. Then $V$ is invariant and
\[
   \liminf_j q_{M_j}(V_j)\ \ge\
   \frac{a\chi_P q_P(V)+b\chi_Q q_Q(V)}{a\chi_P+b\chi_Q}.
\]
The same assertion holds along subsequences. At $V=V_j=0$ this
uses only the reading rates of $P,Q$; the blocks themselves need
not be affinely irreducible.
\end{lem}
\begin{proof}
Invariance is closed, and dimensions agree eventually since
orthogonal projections at operator distance less than one have
the same rank. Fix $m\ge1$. For the finitely many words in $P^m$
the projected normalized centers move by less than one eventually.
Thus $R_m(P,V_j)\ge R_m(P,V)-C'$ with $C'$ depending only on $d$,
and likewise for $Q$. For $j\ge m$ both run lengths are divisible
by $m$. Split each run into $m$-blocks and apply \eqref{plus}.
Concatenating further independent copies gives
\[
 \chi_{M_j}(q_{M_j}(V_j)-\dim V_j)\ \ge\
 \sum_{(B,t)=(P,a),(Q,b)}
     \frac{j!\lfloor tj\rfloor}{m}\big(R_m(B,V)-C-C'\big)-3C .
\]
Indeed the single-block reading of $M_j$ minus $C$ is a lower bound
on its asymptotic reading per copy. Divide by $N_j$, take the lower
limit in $j$, then let $m\to\infty$. No uniform convergence of rates
over a Grassmannian is used.
\end{proof}

\subsection*{Approximating the top dimension}
A \emph{pack} of length $L>0$ is a finite family of original words
of common ratio $r=e^{-L}$ whose normalized centers have mutual
distances greater than $g=2R+d+2$. The number of original letters
need not be constant. A nonempty pack with $M$ words, sampled
uniformly, has reading dimension $(\log M)/L$: after $n$ choices
the normalized center cell distinguishes the whole string. Indeed
different first choices applied to points of norm at most $R$
give images more than $(d+1)r$ apart. Apply this at the first
difference and scale back. The same separation and the uniform
product law give a set of dimension $(\log M)/L$ inside $X$ by
the elementary mass bound on cylinders. Consequently
\begin{equation}\label{caps}
              M\le e^{DL},\qquad M_V\le e^{kL}
\end{equation}
where $M_V$ counts any one exact quotient label for an invariant
$V$ of dimension $k$. For the second inequality use that subpack:
all its infinite tails project to the unique fixed point of its
one quotient map. These arguments do not require irreducibility
of a pack.

For every $\eps>0$ there is a pack of words of the same letter count
with $(\log M)/L>D-\eps$. At word length $n$ group by letter
counts and by the residues of the $d$ coordinates of $[C_w]$
modulo $g+1$. There are only polynomially many classes; the
ratio is constant within a class. Choose one representative per
distinct cell in each class. These form packs. Every cylinder is
covered by a ball about the representative translation with radius
$(R+d)r_w$. If all the pack sizes were at most $e^{(D-\eps)L}$,
the sum of diameters to the power $D-\eps/2$ would tend to zero:
the polynomial factor is beaten by $\max_w r_w^{\eps/2}$
over words of length $n$. This is impossible. It suffices here to
consider $0<\eps<D$; if $D=0$ a singleton suffices.

Use such a pack $P$ with a constant message, so
$c_P/\chi_P=d_P>D-\eps$. Let $Q$ be the original letters with
probabilities $r_a^\sigma$, also with a constant message. Then
$c_Q=\sigma\chi_Q$. Fix a small $\theta>0$, and set $a\chi_P=1$,
$b\chi_Q=\theta$. Taking $\eps<\theta(\sigma-D)$ ensures
\eqref{gain}. Lemma~\ref{moving} at zero gives limiting lower bound
$(D-\eps)/(1+\theta)$ for the dimensions of these plans. Thus
\begin{equation}\label{near}
                   \sup_{P\text{ a plan}} d_P=D.
\end{equation}

\section{Selecting one subspace}\label{rank}

All prices in this section are for plans. Say that $k$ is
\emph{uniform} if
\[
 \forall t>0\quad \exists\eta>0\quad \forall P\text{ with }d_P>D-\eta\quad
 \exists V:\quad \dim V\ge k,\qquad q_P(V)\le d_P+t .
\]
Here and below subspaces in a price comparison are invariant. One
is uniform by the strict entropy credit and \eqref{exact}. Take the
\emph{largest} uniform $k$. As $q_P(V)\ge\dim V$, we have
$1\le k\le D<d$. Since $k+1$ is not uniform, there is a $c>0$
and there are plans $P$ with $d_P$ arbitrarily close to $D$ satisfying
\begin{equation}\label{scarce}
              q_P(V)\le d_P+c\quad\Longrightarrow\quad
              \dim V\le k.
\end{equation}
For any such $P$ at most one subspace of dimension at least $k$
has price at most $d_P+c/2$. Two such subspaces would, by
\eqref{sum}, have sum of dimension at most $k$.

\begin{lem}[Common direction]\label{pair}
There is a $\rho>0$ such that whenever $d_P,d_Q>D-\rho$ there
exists $W$ with
\[
   \dim W\ge k,\qquad
   q_P(W)\le d_P+c/2,\qquad q_Q(W)\le d_Q+c/2.
\]
\end{lem}
\begin{proof}
Choose $\eta$ by uniformity for $t=c/8$ and take
$\rho=\min(\eta,c/8)$. Mix $P,Q$ using $a\chi_P=b\chi_Q=1$.
By Lemma~\ref{moving} at zero, the mixtures eventually have
dimension greater than $D-\eta$. Choose witnesses $V_j$ to
uniformity for them. Pass to a subsequence on which the
projections converge; their limit is a projection with invariant
kernel $W$ of dimension at least $k$. Lemma~\ref{moving} now gives
\[
       q_P(W)+q_Q(W)\le 2(D+c/8).
\]
The sum of the two nonnegative excesses over $d_P,d_Q$ is
at most $c/2$, proving the result.
\end{proof}

\begin{prop}[Fixed subspace with small exact entropy]\label{locked}
There exists one invariant $V$ of dimension $k$ such that for
every $\eps>0$ some plan $P$ satisfies
\begin{equation}\label{target}
  d_P>D-\eps,\qquad k+h_P(V)/\chi_P\le D+\eps .
\end{equation}
\end{prop}
\begin{proof}
Fix a reference plan $P_*$ satisfying \eqref{scarce} with
$d_{P_*}>D-\rho$. Apply Lemma~\ref{pair} to $P_*,P_*$ to obtain its
unique witness $V$. For a given $\eps$, choose another plan $P$
satisfying \eqref{scarce} with $d_P$ close enough to $D$ to apply
both Lemma~\ref{pair} and uniformity at $\min(\eps,c/2)$, and
with $d_P>D-\eps$. The witness shared with $P_*$ must be $V$.
Uniqueness now at $P$ shows its uniformity witness must also
be $V$. Hence $q_P(V)\le d_P+\eps$. Any strictly larger subspace
would violate \eqref{scarce} if its price were no larger than
$q_P(V)$. Thus $q_P(V)=p_P(V)$ by \eqref{exact}.
\end{proof}

The distinction between largest uniform rank and largest rank for
a particular law matters. The argument uses just a join inequality,
common approximate minimizers for pairs and a finite bound on rank.

\section{Many words with many exact companions}

For a pack and a word $w$ in it call the words of the pack with
the same quotient map as $w$ its \emph{class}. The following
simultaneous conclusion does not follow just by taking the most
probable quotient label.

\begin{prop}\label{rich}
For the fixed $V$ of Proposition~\ref{locked}, and every $\eps>0$,
there is a pack of length $L\ge 1$ with at least $e^{(D-\eps)L}$
words in total and at least $e^{(k-\eps)L}$ words in each nonempty
class.
\end{prop}
\begin{proof}
Take a plan $P$ from \eqref{target} with error $\eps/8$. Consider a
random string of $n$ of its symbols and flatten it to an original
word $w$. Record
\begin{itemize}
\item $Q=[C_w]$, the full cell;
\item $K$, the vector of counts of the \emph{plan} symbols
and the color of $Q$ modulo $g+1$;
\item $B=f_{w,V}$, the exact quotient map.
\end{itemize}
Within a fixed key $K$ the length $L=\ell_w$ is fixed. Any
selection of one representative per distinct $Q$ there is a pack.
We have $\E L=n\chi_P$, $H(K)=O_P(\log(n+1))$,
$H(B)=n h_P(V)+o(n)$ and $H(Q\mid L)=n\chi_P d_P+o(n)$.
By \eqref{target}, for all sufficiently large $n$,
\begin{equation}\label{enough}
       2H(Q\mid L)>(D+k-\eps)\E L+2H(K)+2\log 2+H(B).
\end{equation}
We may also ensure $L\ge1$ for every string.

For each $K$ choose a largest family of representatives with
distinct $Q$ in which every represented $B$ occurs at least
$e^{(k-\eps)L}$ times. Allow the empty family. Flag a string
by $J=1$ if its cell $Q$ is used in this family, even if the
string itself was not chosen and has a different label.
For any fixed $B$ fewer than $e^{(k-\eps)L}$ unflagged cells
are possible: otherwise add that many distinct-cell representatives
of this one label, contradicting maximality.

Suppose no chosen family reaches $e^{(D-\eps)L}$. The following
bounds on logarithmic support sizes now hold in each conditional
cell:
\[
\begin{array}{c|cc}
 & Q\text{ given }K,J & Q\text{ given }K,J,B\\ \hline
 J=1 &(D-\eps)L & kL\\
 J=0 &DL & (k-\eps)L .
\end{array}
\]
For the off-diagonal estimates use \eqref{caps}, applied to
arbitrary distinct-cell representatives, not necessarily the
chosen ones. Averaging shows
\[
 H(Q\mid K,J)+H(Q\mid K,J,B)\le (D+k-\eps)\E L.
\]
The left side is at least $2H(Q\mid L)-2H(K)-2\log 2-H(B)$.
This contradicts \eqref{enough}. The successful family, read as
original words, gives the required pack.
\end{proof}

\section{A compact set and all its slices}\label{compact}

Choose a pack for each error $1/(i+1)$, $i\ge0$, and denote the
corresponding length by $L(i)$. At stage $n\ge0$ take the largest
$i\le n$ with $(i+1)L(i)\le n$, using $i=0$ if none exists.
Write $L_n,\eps_n$ for the selected length and error, and put
\[
 T_n=\sum_{j<n} L_j,\qquad E_n=\sum_{j<n}\eps_j L_j,\qquad
 \rho_n=\exp(-T_n).
\]
Every fixed $i$ is eventually eligible. Hence $\eps_n\to0$,
$T_n\ge n$, $E_n=o(T_n)$ and $L_n=o(T_n)$, the last because
$L_n\le n\eps_n$ eventually.

Take $F$ to be the image of the product of these finite packs under
infinite composition. The coding is continuous, with a tail of
norm at most $R$ at every stage, so $F$ is compact. It is contained
in $X$ by starting the finite compositions at any point of $X$.
Two coded points at distance at most $\rho_n$ must agree on their
first $n$ symbols by separation at the first difference.

Give the stages independent uniform laws. Any set of diameter
at most $\rho_n$ has mass at most $\exp(-DT_n+E_n)$.
For $0<b<D$, eventually this is at most $\rho_{n+1}^b$,
because $L_n=o(T_n)$. Interpolating between $\rho_n$ and
$\rho_{n+1}$ gives the small-set mass bound $r^b$ at all
sufficiently small diameters $r$. Thus $\dd F=D$.

Now fix any $x\in F$. At each stage independently restrict the
choices to the exact class of the symbol coding $x$. The
resulting compact subset lies in $F\cap(x+V)$: the quotient maps
agree at every stage and their compositions agree on every
projected tail input. The same mass argument applies with $k$
instead of $D$, proving \eqref{all}. Thus $F\subseteq G_V$
and \eqref{full} follows.

For the footprint $\pi_V F$, a projected ball of radius $r$
lifts inside the bounded coding region to a set covered by
$O_{R,d}(r^{-k})$ sets of diameter at most $(k+2)r$, by gridding
the $V$ coordinate. The preceding mass bound applied with
$k<b<D$ yields $\dd\pi_V F\ge D-k$; if $D=k$ this is automatic.
On the other hand, the number of exact classes at stage $j$ is at
most $\exp((D-k+\eps_j)L_j)$ by \eqref{caps} and
Proposition~\ref{rich}. Consequently the projected prefixes give
a cover of $\pi_V F$ by at most
$\exp((D-k)T_n+E_n)$ sets of diameter at most $2R\rho_n$.
This also gives the matching upper bound. To pass to the possibly
larger footprint of \emph{all} good points we include a general
covering argument.

\begin{lem}\label{slicing}
Let $X$ be compact in a metric space, $f$ nonexpanding into
another metric space, and $Y$ any set of parameters. For
$a,b>0$, if $\dd X<a+b$ and
$\dd(X\cap f^{-1}(y))>b$ for all $y\in Y$, then $\dd Y\le a$.
\end{lem}
\begin{proof}
Say that a set is cheap at radius $\delta$ and exponent $b$ if
it has a finite closed-ball cover with positive radii $r_i\le\delta$
and $\sum r_i^b<1$. A set cheap at every positive radius has
dimension at most $b$, by the bound $2^b$ on its Hausdorff
$b$-measure. By a countable union over $\delta=1/m$, $m\ge1$,
we may suppose no indicated fiber is cheap at one fixed $\delta$.

Cover $X$ by finitely many closed balls of radii $r_i\le\delta$
as small as desired with $\sum r_i^{a+b}<4^{-a}$, possible by
compactness and the dimension hypothesis, first taking an open
ball cover. Project centers by $f$, retain the radii and call
the resulting closed balls $B_i$. At every $y\in Y$,
$\sum_{i:y\in B_i}r_i^b\ge1$, since those source balls cover
the fiber. Set $c_i=(4r_i)^a$ and $w_i=r_i^b$. Thus
$\sum_i w_i c_i<1$.

Here is the rounding argument. More generally assume the coverage
is at least $T$ and the weighted cost less than $T$. From the
positive-weight balls choose a disjoint subfamily whose fourfold
enlargements cover their union, for instance by decreasing radii.
If the sum of $c_i$ over this subfamily is less than one, we
are done. Otherwise subtract the smallest selected weight from
every selected weight and from $T$. Coverage drops by at most
that amount by disjointness, and cost drops by at least that
amount. At least one ball disappears, and the new $T$ is positive
by the strict cost inequality. Finite induction gives the desired
enlarged cover (the empty parameter set is immediate). Thus the
parameter set is cheap at arbitrarily small radii for exponent $a$.
\end{proof}

Apply Lemma~\ref{slicing} with $f=\pi_V$, $Y=\pi_V G_V$,
$a>D-k$ and $b<k$ sufficiently close to $k$. This proves
\eqref{par} and finishes the proof of Theorem~\ref{setthm}.

\section{Formal verification and provenance}\label{audit}

The three main statements have Lean~4 proofs from the indicated
hypotheses. Each link below points to a separate statement file
which imports a completed proof and expresses the conclusion using
ordinary Lean and Mathlib objects:
\begin{itemize}
\item \entry{similarity-dimension}{Theorem~\ref{main}: measure dimension}.
The entropy is a sum over words with the combined probability of
each exact quotient map inside the logarithm. The minimum is an
\texttt{IsLeast} statement. The conclusions include the local limit
and the two Hausdorff assertions.
\item \entry{similarity-slices}{Theorem~\ref{slices}: almost sure slices}.
The file also gives the unstrengthened trichotomy and the existence
and uniqueness of the similarity exponent.
\item \entry{fixed-slices}{Theorem~\ref{setthm}: full-dimensional
set of points on full slices}. The quantifier for $V$ precedes the choice of
the compact subset; the assertion for every point of $F$ is
about slices of $F$ itself.
\end{itemize}

The source is in \href{\base/tree/\snap}{\texttt{AxelHu/entropy-and-tensors}}.
For a stable copy use commit
\begin{center}\texttt{\snap}\end{center}
The online
\href{\base/blob/\snap/papers/similarity-guide.md}{proof guide}
links the statements and their proofs. In particular the three
entry files above are not hypotheses in the proofs. For the
combined check, use the pinned Lean and Mathlib versions
(4.29.0) and run from the root of that snapshot:
\begin{verbatim}
lake exe cache get
lake build FixedSlices
for p in similarity-dimension similarity-slices fixed-slices
do
  lake env lean -t0 -DwarningAsError=true \
    "papers/$p/Statement.lean" || exit 1
done
lake env lean -t0 -DwarningAsError=true papers/fixed-slices/Audit.lean
lake env leanchecker --fresh -v FixedSlices
\end{verbatim}
The \href{\base/blob/\snap/papers/fixed-slices/Audit.lean}{audit}
covers the 537 local modules in the import closure. It rejects local
axioms and unsafe declarations, and checks transitive axiom use against
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Kernel checking concerns the formal statements; it does not verify
that an informal interpretation agrees with them or replace review
of the exposition.

\paragraph{Source of this article.}
This is a unified account of material previously posted as research
notes in the same repository. It develops the finite-word proof of the
\href{\base/tree/\snap/papers/similarity-dimension}{measure formula}
and combines it with the proofs of the
\href{\base/tree/\snap/papers/similarity-slices}{almost sure} and
\href{\base/tree/\snap/papers/fixed-slices}{compact-set} slicing
results. An \href{\base/tree/\snap/papers/similarity-overlap}{earlier
analytic argument} is not required here. A
\href{\base/tree/\snap/papers/critical-slices}{separate follow-up}
characterizes a choice of $V$ by a property of projections after
discarding countably many sets of smaller dimension. This additional
characterization is not used in this article.

Dot, an AI assistant, did substantial mathematical and expository work
on this project, including the search for proofs, preparation and
testing of the formalization, and drafting and revising this article.
This work is not an institutional publication of OpenAI.

\begin{samepage}

\end{samepage}
\end{document}